\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb, amsmath, amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage[colorlinks=true, linkcolor=blue, urlcolor=cyan, citecolor=red]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\title{An algebraic formulation of the exclusion of Landau--Siegel zeros}
\author{Ramdin Mawia\thanks{Indian Statistical Institute, Bangalore Centre, 8th Mile, Mysore Road, RVCE Post, Bangalore - 560059, Karnataka, India.}}

\date{}
	
\begin{document}
	
\maketitle
{\renewcommand{\thefootnote}{}%
	\footnotetext{2020 \emph{Mathematics subject classification.} 11M20.}%
	\footnotetext{\emph{Key words and phrases.} Landau--Siegel zeros.}}
	
	\begin{abstract}
		We present a purely algebraic exposition of Ben Green's variant of the OpenAI proof excluding Landau--Siegel zeros. Working directly with the quadratic field $K = \mathbb{Q}(\sqrt{d})$, its ring of integers $\mathcal{O}_K$, and a jet-evaluation map on bivariate polynomials along the Galois graph $\{(\alpha, \alpha') : \alpha \in \mathcal{O}_K\}$, we replace Green's Gram matrix by two more natural invariants: \textbf{(A)} the Weil restriction of scalars $G = \operatorname{Res}_{K/\mathbb{Q}}(M) \in \mathrm{M}_{2RS}(\mathbb{Z})$ of a full-rank evaluation submatrix $M \in \mathrm{M}_{RS}(\mathcal{O}_K)$, whose determinant is the field norm $\mathrm{N}_{K/\mathbb{Q}}(\det M)$; and \textbf{(B)} a coordinate-free lattice index $I = [\Lambda_{\mathrm{sat}} : \Lambda]$ that avoids any choice of minor. In both settings, comparing archimedean and non-archimedean sizes reduces directly to the product formula and Hadamard's inequality. 
	\end{abstract}

	\section{Introduction}
	
	Let $\chi$ be a primitive, nonprincipal real Dirichlet character of
	sufficiently large conductor $q$. Then $\chi$ is the Kronecker symbol
	$\left(\frac{D}{\cdot}\right)$ of a unique fundamental discriminant $D$ with
	$|D| = q$; writing $D = d$ or $D = 4d$ with $d \neq 1$ squarefree, according
	as $d \equiv 1 \pmod 4$ or $d \equiv 2, 3 \pmod 4$, the quadratic field
	$K = \mathbb{Q}(\sqrt{d})$ has discriminant $D$, so that $q = |d|$ or
	$q = 4|d|$ (in particular $|d| \le q$), and a rational prime $p$ is inert in
	$K$ if and only if $\chi(p) = -1$. Let $C$ be a sufficiently large even integer. The main result of~\cite{openai2026siegel,green2026siegel} is the following bound on inert primes.
	
	\begin{theorem}\label{thm:main}
		Set $X := q^{C}$. Then
		\[
		\sum_{\substack{p \le X \\ \chi(p) = -1}} \frac{\log p}{p} \le \left(\frac{1}{2} + O\!\left(\frac{1}{C}\right)\right)\log X + O_C(1).
		\]
	\end{theorem}
	
	As explained in~\cite{openai2026siegel} (see also the expositions of Banks~\cite{banks2026siegel} and Kerr~\cite{kerr2026siegel}), Theorem~\ref{thm:main} implies the non-existence of Landau--Siegel zeros for $L(s, \chi)$. In Green's exposition~\cite{green2026siegel} (followed in Tao's blog post \cite{tao2026siegel}), the proof constructs a rectangular evaluation matrix $V$ with entries in $\mathcal{O} = \mathbb{Z}[\sqrt{d}]$ and forms a square integer Gram matrix $G$ using the trace pairing $\langle \alpha, \beta \rangle = \operatorname{tr}_{K/\mathbb{Q}}(\alpha \overline{\beta})$, where the bar denotes complex conjugation. While elementary, this Gram matrix introduces an artificial Hermitian inner product, treats real ($d > 0$) and imaginary ($d < 0$) quadratic fields asymmetrically, and squares the matrix.
	
	The purpose of this note is to place the argument in its natural algebraic setting over $K = \mathbb{Q}(\sqrt{d})$ and to present two clean alternatives to the Gram matrix:
	\begin{itemize}
		\item \textbf{Approach A (Section~\ref{sec:weil}):} Choose a nonsingular $(RS) \times (RS)$ submatrix $M \in \mathrm{M}_{RS}(\mathcal{O}_K)$ of $V$ and pass to its Weil restriction of scalars $G = \operatorname{Res}_{K/\mathbb{Q}}(M) \in \mathrm{M}_{2RS}(\mathbb{Z})$. Then $\det G = \mathrm{N}_{K/\mathbb{Q}}(\det M) = (\det M)(\det M')$, where $M'$ is the (entry-wise) Galois conjugate of $M$, so the comparison of archimedean and $p$-adic sizes is literally the product formula for $\Delta := \det M \in \mathcal{O}_K \setminus \{0\}$.
		\item \textbf{Approach B (Section~\ref{sec:lattice}):} Avoid choosing a minor altogether by working with the finite index $I := [\Lambda_{\mathrm{sat}} : \Lambda]$ of the image lattice $\Lambda = \operatorname{Ev}(\mathcal{P}_{R,S})$ inside its saturation $\Lambda_{\mathrm{sat}} = (\Lambda \otimes_{\mathbb{Z}} \mathbb{Q}) \cap \mathcal{O}_K^{N^2 J}$.
	\end{itemize}
	
	\section{The algebraic setting}
	

	Let $K = \mathbb{Q}(\sqrt{d})$ be a quadratic field with ring of integers $\mathcal{O}_K = \mathbb{Z}[\omega]$ and nontrivial Galois automorphism $\sigma : K \to K$, $\alpha \mapsto \alpha'$. Here, $\omega$ denotes either $(1+\sqrt{d})/2$  or $\sqrt{d}$ depending on whether $d\equiv 1\pmod{4}$ or not. We note that $\omega$ satisfies $\omega^2 - \mathfrak{t}\omega + \mathfrak{n} = 0$, where $(\mathfrak{t,n}) = (1, {(1-d)}/{4})$ if $d \equiv 1 \pmod 4$ and $(\mathfrak{t,n}) = (0, -d)$ if $d \equiv 2, 3 \pmod 4$. We also write $\omega' = \mathfrak{t} - \omega$. Although, as is done in \cite{green2026siegel}, it is perfectly possible to work with the order $\mathcal{O}=\mathbb{Z}[\sqrt{d}]$, we prefer to work with the maximal order $\mathcal{O}_K$ for consistency of exposition.

	Define the free $\mathcal{O}_K$-module of rank $RS$
	\[
	\mathcal{P}_{R,S} := \operatorname{Span}_{\mathcal{O}_K}\big\{ z^r (z')^s : 0 \le r < R,\; 0 \le s < S \big\} \subset \mathcal{O}_K[z, z'].
	\]
	Consider the $N^2$ integral elements $\alpha_i = x_i + y_i \omega \in \mathcal{O}_K$ with $x_i, y_i \in \mathbb{Z}$ and $0 \le x_i, y_i < N$, listed in some fixed but arbitrary order for $1 \le i \le N^2$, and set $P_i := (\alpha_i, \alpha'_i) \in \mathcal{O}_K \times \mathcal{O}_K$. We define the $\mathcal{O}_K$-linear $J$-jet evaluation map along the $z$-coordinate:
	\begin{equation}\label{eq:ev-map}
		\operatorname{Ev} : \mathcal{P}_{R,S} \longrightarrow \mathcal{O}_K^{N^2 J}, \qquad
		F(z, z') \longmapsto \Big( \partial_z^j F(\alpha_i, \alpha'_i) \Big)_{1 \le i \le N^2,\; 0 \le j < J}.
	\end{equation}
	In the monomial $\mathcal{O}_K$-basis $\{z^r (z')^s\}$ of $\mathcal{P}_{R,S}$, the map $\operatorname{Ev}$ is represented by the $(RS) \times (N^2 J)$ matrix $V$ with entries in $\mathcal{O}_K$ whose $(r,s)$-row is
	\[
	v_{r,s} := \operatorname{Ev}\big(z^r (z')^s\big) = \Big( \partial_z^j \big(z^r (z')^s\big)\big|_{(z,z') = P_i} \Big)_{1 \le i \le N^2,\; 0 \le j < J} \in \mathcal{O}_K^{N^2 J}.
	\]
	
	The arithmetic heart of the proof is the following Galois--Frobenius coincidence at inert primes.

	\begin{lemma}\label{lem:galois-frobenius}
		Let $p$ be a rational prime that is inert in $K$, so that $p\mathcal{O}_K$ is a prime ideal of $\mathcal{O}_K$ with residue field $\mathcal{O}_K / p\mathcal{O}_K \cong \mathbb{F}_{p^2}$ (equivalently, $\chi(p) = -1$). Define
		\[
		\psi(z, z') := z^p - z' \in \mathbb{Z}[z, z'].
		\]
		Then:
		\begin{enumerate}
			\item $\psi(\alpha, \alpha') \in p\mathcal{O}_K$ for every $\alpha \in \mathcal{O}_K$;
			\item $\partial_z^j \psi(\alpha, \beta) \in p\mathcal{O}_K$ for every integer $j \ge 1$ and all $\alpha, \beta \in \mathcal{O}_K$;
			\item for all integers $h, j \ge 0$, every polynomial $Q \in \mathcal{O}_K[z, z']$, and every $\alpha \in \mathcal{O}_K$,
			\[
			\partial_z^j \big(\psi(z, z')^h Q(z, z')\big)\Big|_{(z,z') = (\alpha, \alpha')} \in p^h \mathcal{O}_K.
			\]
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Since $\sigma(p\mathcal{O}_K) = p\mathcal{O}_K$, the Galois automorphism $\sigma$ descends to an $\mathbb{F}_p$-automorphism $\bar{\sigma}$ of the quadratic extension $\mathcal{O}_K / p\mathcal{O}_K \cong \mathbb{F}_{p^2}$. Because $\operatorname{Gal}(\mathbb{F}_{p^2}/\mathbb{F}_p)$ has order $2$ and is generated by the Frobenius map $u \mapsto u^p$, it suffices for~(1) to verify that $\bar{\sigma} \neq \mathrm{id}$. Writing $\mathcal{O}_K = \mathbb{Z}[\omega]$, the field discriminant satisfies $\Delta_K = (\omega - \omega')^2$. Since $p$ is inert, it is unramified in $K$, so $p \nmid \Delta_K$. Consequently $\omega - \omega' \notin p\mathcal{O}_K$ (otherwise $\Delta_K \in p^2 \mathcal{O}_K \cap \mathbb{Z} = p^2\mathbb{Z}$), which means $\bar{\sigma}(\bar{\omega}) = \bar{\omega}' \neq \bar{\omega}$ in $\mathcal{O}_K / p\mathcal{O}_K$. Thus $\bar{\sigma}(u) = u^p$ for all $u \in \mathcal{O}_K / p\mathcal{O}_K$, giving $\alpha^p - \alpha' \in p\mathcal{O}_K$ for every $\alpha \in \mathcal{O}_K$.
		
		For~(2), direct differentiation yields
		\[
		\partial_z^j \psi(z, z') =
		\begin{cases}
			p(p-1)\cdots(p-j+1)\, z^{p-j} & \text{if } 1 \le j \le p, \\
			0 & \text{if } j > p,
		\end{cases}
		\]
		which lies in $p\mathbb{Z}[z]$ for all $j \ge 1$ and hence takes values in $p\mathcal{O}_K$ on $\mathcal{O}_K \times \mathcal{O}_K$.
		
		Finally, (3) follows immediately from~(1) and~(2) by the Leibniz product rule: expanding $\partial_z^j(\psi^h Q)$ produces a $\mathbb{Z}$-linear combination of products of the form $\big(\prod_{m=1}^h \partial_z^{j_m}\psi\big)\,\partial_z^{j_0} Q$. Evaluated at $(\alpha, \alpha')$, each of the $h$ factors $\partial_z^{j_m}\psi(\alpha, \alpha')$ lies in $p\mathcal{O}_K$ (by~(1) if $j_m = 0$ and by~(2) if $j_m \ge 1$), while $\partial_z^{j_0} Q(\alpha, \alpha') \in \mathcal{O}_K$. Hence the entire sum lies in $p^h\mathcal{O}_K$.
	\end{proof}

	Geometrically, Lemma~\ref{lem:galois-frobenius} says that modulo the prime ideal $p\mathcal{O}_K$, the Galois graph $\{(\alpha, \alpha') : \alpha \in \mathcal{O}_K\}$ coincides with the Frobenius graph $\{(\alpha, \alpha^p) : \alpha \in \mathcal{O}_K\}$ cut out by $\psi(z, z') = 0$.

	Next, to ensure that our algebraic invariants are nonzero, we recall, without proof, the zero-estimate of~\cite{green2026siegel}, which implies that $\operatorname{Ev}$ is injective.
	
	\begin{lemma}\label{lem:inj}
		Let $R, S, J, n$ be positive integers, and let $P_i = (z_i, z'_i) \in \mathbb{C}^2$ ($1 \le i \le n$) be points such that:
		\begin{enumerate}
			\item the coordinates $z'_i$ are pairwise distinct, and
			\item for every nonzero polynomial $F \in \mathbb{C}[z, z']$,
			\[
			\#\{i : F(P_i) = 0\} \le J \deg F,
			\]
			where $\deg F$ denotes the total degree of $F$.
		\end{enumerate}
		If $nJ > 2RS + J(R + S)$, then the $RS$ vectors $\big(\partial_z^j (z^r (z')^s)|_{P_i}\big)_{1 \le i \le n,\, 0 \le j < J}$ ($0 \le r < R$, $0 \le s < S$) are linearly independent over $\mathbb{C}$.
	\end{lemma}

	For our points $P_i = (\alpha_i, \alpha'_i)$ with $0 \le x_i, y_i < N$ and parameters
	\begin{equation}\label{eq:params}
		R = X, \qquad S = J = \lfloor X/C \rfloor, \qquad N = 2X^{1/2},
	\end{equation}
	as in \cite{green2026siegel}, hypothesis~(1) is immediate, hypothesis~(2) follows from the Schwarz--Zippel lemma since $J \ge N$, and $N^2 J > 2RS + J(R+S)$ holds for $C>1$, and $(x,y)\mapsto (x+\omega y,x+\omega'y)$ is an invertible linear change of variables. Hence $\operatorname{Ev} : \mathcal{P}_{R,S} \to \mathcal{O}_K^{N^2 J}$ is injective.
	
	\section{Approach A: Weil restriction of a full-rank submatrix}\label{sec:weil}
	
	Since $\operatorname{Ev}$ is injective, the $(RS) \times (N^2 J)$ matrix $V$ has rank $RS$ over $K$. We may therefore select a nonsingular $(RS) \times (RS)$ submatrix (see the remark on \textit{p}.~2 of \cite{green2026siegel})
	\[
	M \in \mathrm{M}_{RS}(\mathcal{O}_K)
	\]
	of $V$, whose $(r,s)$-row we denote by $w_{r,s} \in \mathcal{O}_K^{RS}$.
	
	Let $\{e_1, \dots, e_{RS}\}$ be the standard $\mathcal{O}_K$-basis of $\mathcal{O}_K^{RS}$. Note that $\mathcal{O}_K = \mathbb{Z} \oplus \mathbb{Z}\omega$.  Writing $M = A + B\omega$ uniquely with $A, B \in \mathrm{M}_{RS}(\mathbb{Z})$, the $\mathbb{Q}$-linear endomorphism $u \mapsto Mu$ of $K^{RS} \cong \mathbb{Q}^{2RS}$ (with respect to the integral basis $\{e_\ell, \omega\,e_\ell\}_{\ell=1}^{RS}$ of $\mathcal{O}_K^{RS}$) is represented by the $(2RS) \times (2RS)$ integer matrix
	\[
	G := \operatorname{Res}_{K/\mathbb{Q}}(M) = \begin{pmatrix} A & -\mathfrak{n}B \\ B & A+\mathfrak{t}B \end{pmatrix} \in \mathrm{M}_{2RS}(\mathbb{Z}).
	\]

	\begin{proposition}\label{prop:detG}
		Set $\Delta := \det M \in \mathcal{O}_K \setminus \{0\}$. Then
		\[
		\det G = (\det M)(\det M') = \mathrm{N}_{K/\mathbb{Q}}(\Delta) \in \mathbb{Z} \setminus \{0\},
		\]
		where $M' = A +(\mathfrak{t}-\omega) B$ is the Galois conjugate of $M$.
	\end{proposition}
	
	\begin{proof}
		Over $K$, conjugating $G$ by block-triangular unipotent matrices yields
		\[
		\begin{pmatrix} I & \omega I \\ 0 & I \end{pmatrix} \begin{pmatrix} A & -\mathfrak{n}B \\ B & A + \mathfrak{t}B \end{pmatrix} \begin{pmatrix} I & -\omega I \\ 0 & I \end{pmatrix} = \begin{pmatrix} A + \omega B & (-\omega^2 + \mathfrak{t}\omega - \mathfrak{n})B \\ B & A + (\mathfrak{t}-\omega)B \end{pmatrix} = \begin{pmatrix} M & 0 \\ B & M' \end{pmatrix}.
		\]
		Taking determinants gives $\det G = (\det M)(\det M') = \mathrm{N}_{K/\mathbb{Q}}(\Delta)$. Since $\det M \ne 0$, we also have $\det M' = \sigma(\det M) \ne 0$, so $\det G \in \mathbb{Z} \setminus \{0\}$.
	\end{proof}
	
	\subsection{Archimedean upper bound}
	
	For $0 \le x, y < N$, it is easy to see that $|x + y\omega|,|x + y\omega'|   \le 2N\sqrt{q}$. Every entry of $w_{r,s}$ and $w'_{r,s}$ is therefore bounded in modulus by $R^J (2N\sqrt{q})^{r+s}$, where the factor $R^J$ accounts for the $z$-derivatives. Since each row has length $RS$,
	\[
	\|w_{r,s}\|_2,\; \|w'_{r,s}\|_2 \le (RS)^{1/2} R^J (2N\sqrt{q})^{r+s}.
	\]
	Applying Hadamard's inequality to $M$ and $M'$ separately and using Proposition~\ref{prop:detG}, we obtain
	\[
	|\det G| = |\det M| \cdot |\det M'| \le \prod_{\substack{0 \le r < R \\ 0 \le s < S}} \|w_{r,s}\|_2 \, \|w'_{r,s}\|_2.
	\]
	Taking logarithms and substituting the parameter choices~\eqref{eq:params} gives
	\begin{align}
		\log |\det G| &\le RS\log(RS) + 2JRS\log R + RS(R+S)\log(2N\sqrt{q}) \nonumber \\
		&= R^2 S \left(\frac{1}{2} + O\!\left(\frac{1}{C}\right)\right)\log X + O(X^3). \label{eq:arch-A}
	\end{align}
	
	\subsection{Non-archimedean lower bound}
	
	\begin{lemma}\label{lem:padic-A}
		Let $p$ be a prime with $\chi(p) = -1$, and set $h_{r,s} := \min(\lfloor r/p \rfloor, S - 1 - s)$. Then
		\[
		p^{2 \sum_{0 \le r < R,\, 0 \le s < S} h_{r,s}} \;\Big|\; \det G \quad \text{in } \mathbb{Z}.
		\]
	\end{lemma}
	
	\begin{proof}
		This is Lemma 5.1 in \cite{green2026siegel}. We essentially reproduce the proof here, adapting the notation to our setting. Order the rows $(r, s)$ by increasing $r$; how the $s$'s are ordered for a given $r$ does not matter. For each $(r, s)$, define the polynomial
		\[
		\tilde{F}_{r,s}(z, z') := z^{r - p h_{r,s}} \psi(z, z')^{h_{r,s}} (z')^s = z^r (z')^s + \sum_{i=1}^{h_{r,s}} (-1)^i \binom{h_{r,s}}{i} z^{r - pi} (z')^{s + i},
		\]
		where $\psi(z, z') = z^p - z'$. By the definition of $h_{r,s}$, every index $(r - pi, s + i)$ lies in $\{0, \dots, R-1\} \times \{0, \dots, S-1\}$ with $r - pi < r$. Thus, replacing each row $w_{r,s}$ of $M$ by
		\[
		\tilde{w}_{r,s} := w_{r,s} + \sum_{i=1}^{h_{r,s}} (-1)^i \binom{h_{r,s}}{i} w_{r - pi,\, s + i}
		\]
		is a unitriangular row operation over $\mathbb{Z}$, yielding a matrix $\tilde{M} \in \mathrm{M}_{RS}(\mathcal{O}_K)$ with $\det \tilde{M} = \det M = \Delta$.
		
		On the other hand, the entries of $\tilde{w}_{r,s}$ are evaluations of $\partial_z^j \tilde{F}_{r,s}$ at the points $P_i = (\alpha_i, \alpha'_i)$. By the Leibniz rule and Lemma~\ref{lem:galois-frobenius}, every entry of $\tilde{w}_{r,s}$ lies in $p^{h_{r,s}}\mathcal{O}_K$. Factoring $p^{h_{r,s}}$ out of row $(r,s)$ of $\tilde{M}$ for each $(r,s)$ gives
		\[
		\Delta = \det \tilde{M} \in p^{\sum_{r,s} h_{r,s}} \mathcal{O}_K.
		\]
		Taking the field norm $\mathrm{N}_{K/\mathbb{Q}} : \mathcal{O}_K \to \mathbb{Z}$ and using $\mathrm{N}_{K/\mathbb{Q}}(p) = p^{[K:\mathbb{Q}]} = p^2$, we conclude that $p^{2 \sum_{r,s} h_{r,s}}$ divides $\mathrm{N}_{K/\mathbb{Q}}(\Delta) = \det G$ in $\mathbb{Z}$.
	\end{proof}
	
	\section{Approach B: Coordinate-free lattice index}\label{sec:lattice}
	
	This is essentially the exposition in \cite{tao2026siegel}. One may avoid choosing a full-rank minor $M$ altogether by replacing $|\det G|$ with a canonical lattice index. View $\mathcal{O}_K^{N^2 J}$ as a free $\mathbb{Z}$-module of rank $2 N^2 J$ via the basis $\{1, \omega\}$ of $\mathcal{O}_K$, and consider the image lattice
	\[
	\Lambda := \operatorname{Ev}(\mathcal{P}_{R,S}) \subset \mathcal{O}_K^{N^2 J}.
	\]
	By Lemma~\ref{lem:inj}, $\Lambda$ is a free $\mathbb{Z}$-module of rank $2RS$. Define its saturation inside $\mathcal{O}_K^{N^2 J}$ by
	\[
	\Lambda_{\mathrm{sat}} := (\Lambda \otimes_{\mathbb{Z}} \mathbb{Q}) \cap \mathcal{O}_K^{N^2 J}.
	\]
	Then $\Lambda \subseteq \Lambda_{\mathrm{sat}}$ are $\mathbb{Z}$-lattices of the same rank $2RS$, so the index
	\[
	I := [\Lambda_{\mathrm{sat}} : \Lambda] \in \mathbb{Z}_{>0}
	\]
	is a well-defined, nonzero positive integer depending only on $\operatorname{Ev}$.
	
	\subsection{Non-archimedean lower bound}
	
	\begin{lemma}\label{lem:padic-B}
		For every prime $p$ with $\chi(p) = -1$,
		\[
		p^{2 \sum_{0 \le r < R,\, 0 \le s < S} h_{r,s}} \;\Big|\; I.
		\]
	\end{lemma}
	
	\begin{proof}
		Let $\tilde{v}_{r,s} := \operatorname{Ev}(\tilde{F}_{r,s}) \in \Lambda$, where $\tilde{F}_{r,s}$ is the polynomial from the proof of Lemma~\ref{lem:padic-A}. Because the transition from $\{z^r (z')^s\}$ to $\{\tilde{F}_{r,s}\}$ is unitriangular over $\mathbb{Z}$, the $2RS$ vectors
		\[
		\big\{\tilde{v}_{r,s},\; \omega\,\tilde{v}_{r,s} : 0 \le r < R,\; 0 \le s < S\big\}
		\]
		form a $\mathbb{Z}$-basis of $\Lambda$. By Lemma~\ref{lem:galois-frobenius}, each $\tilde{v}_{r,s}$ lies in $p^{h_{r,s}} \mathcal{O}_K^{N^2 J}$, so the scaled vectors $p^{-h_{r,s}} \tilde{v}_{r,s}$ and $p^{-h_{r,s}} \omega\,\tilde{v}_{r,s}$ lie in $(\Lambda \otimes_{\mathbb{Z}} \mathbb{Q}) \cap \mathcal{O}_K^{N^2 J} = \Lambda_{\mathrm{sat}}$. Let $\Lambda_p \subseteq \Lambda_{\mathrm{sat}}$ be the $\mathbb{Z}$-lattice they span. Then $\Lambda \subseteq \Lambda_p \subseteq \Lambda_{\mathrm{sat}}$ and
		\[
		[\Lambda_p : \Lambda] = \prod_{0 \le r < R,\, 0 \le s < S} p^{2 h_{r,s}} = p^{2 \sum_{r,s} h_{r,s}},
		\]
		which therefore divides $I = [\Lambda_{\mathrm{sat}} : \Lambda]$.
	\end{proof}
	
	\subsection{Archimedean upper bound}
	
	Consider the Minkowski embedding $\iota : \mathcal{O}_K \hookrightarrow \mathbb{C}^2$, $\alpha \mapsto (\alpha, \alpha')$, extended coordinatewise to $\iota : \mathcal{O}_K^{N^2 J} \hookrightarrow \mathbb{C}^{2 N^2 J}$ equipped with the standard Hermitian Euclidean norm. For any $\mathbb{Z}$-lattice $L \subset \mathcal{O}_K^{N^2 J}$ of rank $m$, let $\operatorname{covol}(\iota(L))$ denote the $m$-dimensional Euclidean volume of a fundamental parallelotope of $\iota(L)$.
	
	\begin{lemma}\label{lem:covol}
		We have $\operatorname{covol}(\iota(\Lambda_{\mathrm{sat}})) \ge 1$, and consequently $I \le \operatorname{covol}(\iota(\Lambda))$.
	\end{lemma}
	
	\begin{proof}
		On each coordinate $\mathcal{O}_K= \mathbb{Z} \oplus \mathbb{Z}\omega \cong \mathbb{Z}^2$, the real-linear map $\iota(x + y\omega) = (x + y\omega, x + y\omega')$ has Hermitian Gram matrix $H$ in the $\mathbb{Z}$-basis $\{1, \omega\}$ given by
		\[
		H =
		\begin{cases}
			\begin{pmatrix} 2 & 0 \\ 0 & 2|d| \end{pmatrix}
			& \text{if } d \equiv 2, 3 \pmod 4, \\[12pt]
			\begin{pmatrix} 2 & 1 \\ 1 & \dfrac{1+|d|}{2} \end{pmatrix}
			& \text{if } d \equiv 1 \pmod 4,
		\end{cases}
		\]
		where in the second case we used $\omega + \omega' = 1$ and $|\omega|^2 + |\omega'|^2 = \frac{1+|d|}{2}$ (valid for both $d > 0$ and $d < 0$). In the first case the eigenvalues of $H$ are $2$ and $2|d| \ge 2$. In the second case,
		\[
		H - I_2 = \begin{pmatrix} 1 & 1 \\ 1 & \dfrac{|d|-1}{2} \end{pmatrix}
		\]
		has trace $\frac{|d|+1}{2} > 0$ and determinant $\frac{|d|-3}{2} \ge 0$ (since $|d| \ge 3$ for every squarefree $d \equiv 1 \pmod 4$, $d \neq 1$). Thus $H \succeq I_2$ in all cases, meaning every eigenvalue of $H$ is at least $1$.
		
		Hence $\iota : \mathbb{R}^{2 N^2 J} \to \mathbb{C}^{2 N^2 J}$ does not decrease Euclidean lengths, and therefore does not decrease $m$-dimensional volumes on any $m$-dimensional real subspace. In particular, if $B \in \mathrm{M}_{2N^2 J \times 2RS}(\mathbb{Z})$ is the coordinate matrix of any $\mathbb{Z}$-basis of $\Lambda_{\mathrm{sat}} \subset \mathcal{O}_K^{N^2 J} \cong \mathbb{Z}^{2N^2 J}$, then $B^{\rm T} B$ is a positive-definite integer matrix (so $\det(B^{\rm T} B) \ge 1$) and
		\[
		\operatorname{covol}(\iota(\Lambda_{\mathrm{sat}}))
		= \sqrt{\det\!\bigl(B^{\rm T} H^{\oplus N^2 J} B\bigr)}
		\ge \sqrt{\det(B^{\rm T} B)} \ge 1.
		\]
		Consequently,
		\[
		[\Lambda_{\mathrm{sat}} : \Lambda]
		= \frac{\operatorname{covol}(\iota(\Lambda))}{\operatorname{covol}(\iota(\Lambda_{\mathrm{sat}}))}
		\le \operatorname{covol}(\iota(\Lambda)).
		\]
	\end{proof} 
	
	Applying Hadamard's inequality to the $2RS$ $\mathbb{Z}$-generators $\iota(v_{r,s})$ and $\iota(\omega v_{r,s})$ ($0 \le r < R$, $0 \le s < S$) of $\iota(\Lambda)$ gives
	\[
	[\Lambda_{\mathrm{sat}} : \Lambda]
	\le \prod_{\substack{0 \le r < R \\ 0 \le s < S}}
	\|\iota(v_{r,s})\|_2 \, \|\iota(\omega v_{r,s})\|_2.
	\]
	Since $|\omega|, |\omega'| \le \sqrt{q}$ for every fundamental discriminant and each entry of $v_{r,s}$ and $v'_{r,s}$ has modulus at most $R^J (2N\sqrt{q})^{r+s}$, we have
	\[
	\|\iota(v_{r,s})\|_2
	= \bigl(\|v_{r,s}\|_2^2 + \|v'_{r,s}\|_2^2\bigr)^{1/2}
	\le (2N^2 J)^{1/2} R^J (2N\sqrt{q})^{r+s}
	\]
	and
	\[
	\|\iota(\omega v_{r,s})\|_2
	\le \max(|\omega|, |\omega'|)\,\|\iota(v_{r,s})\|_2
	\le \sqrt{q}\,(2N^2 J)^{1/2} R^J (2N\sqrt{q})^{r+s}.
	\]
	Taking logarithms and summing over all $0 \le r < R$ and $0 \le s < S$ yields
	\begin{align}
		\log[\Lambda_{\mathrm{sat}} : \Lambda]
		&\le RS\log(2N^2 J \sqrt{q}) + 2JRS\log R + RS(R+S)\log(2N\sqrt{q})\nonumber \\
		&= R^2 S \left(\frac{1}{2} + O\!\left(\frac{1}{C}\right)\right)\log X + O(X^3). \label{eq:arch-B}
	\end{align}
	
	\begin{remark}[Relation between the two approaches]\label{rem:A-vs-B}
		Let $M$ be any nonsingular $(RS) \times (RS)$ submatrix of $V$ as in
		Section~\ref{sec:weil}, and let
		$\pi : \mathcal{O}_K^{N^2 J} \to \mathcal{O}_K^{RS}$ be the projection onto
		the $RS$ coordinates defining $M$, so that $\pi(v_{r,s}) = w_{r,s}$. Since
		the $w_{r,s}$ are linearly independent over $K$, the map $\pi$ is injective on
		$\Lambda \otimes_{\mathbb{Z}} \mathbb{Q} = \bigoplus_{r,s} K\, v_{r,s}$, hence
		on $\Lambda_{\mathrm{sat}}$, and therefore
		$[\pi(\Lambda_{\mathrm{sat}}) : \pi(\Lambda)] = I$. On the other hand,
		$\pi(\Lambda) = \bigoplus_{r,s} \mathcal{O}_K\, w_{r,s}$ is the image of
		$\mathcal{O}_K^{RS}$ under $u \mapsto uM$ (row vectors), so
		Proposition~\ref{prop:detG}, applied to the transpose of $M$, gives
		$[\mathcal{O}_K^{RS} : \pi(\Lambda)] = |\mathrm{N}_{K/\mathbb{Q}}(\det M)|
		= |\det G|$. The chain
		$\pi(\Lambda) \subseteq \pi(\Lambda_{\mathrm{sat}}) \subseteq \mathcal{O}_K^{RS}$
		then yields
		\[
		|\det G| = I \cdot [\mathcal{O}_K^{RS} : \pi(\Lambda_{\mathrm{sat}})].
		\]
		Thus $I$ divides $|\det G|$ for every choice of $M$. Consequently,
		Lemma~\ref{lem:padic-A} follows from Lemma~\ref{lem:padic-B}; and since
		$I \le |\det G|$, the bound~\eqref{eq:arch-B} follows from~\eqref{eq:arch-A}
		without appealing to Lemma~\ref{lem:covol}.
	\end{remark}
	
	\section{Completion of the Proof}
	
	Let $D \in \mathbb{Z}_{>0}$ denote either $|\det G|$ (Approach~A) or $I$ (Approach~B). Combining the archimedean upper bound (\eqref{eq:arch-A} or~\eqref{eq:arch-B}) with the $p$-adic divisibility bound (Lemma~\ref{lem:padic-A} or Lemma~\ref{lem:padic-B}) via $\sum_{p \le X,\, \chi(p)=-1} v_p(D)\log p \le \log D$, we obtain
	\begin{equation}\label{eq:compare}
		2 \sum_{\substack{p \le X \\ \chi(p) = -1}} \log p \sum_{\substack{0 \le r < R \\ 0 \le s < S}} \min\!\left(\left\lfloor \frac{r}{p} \right\rfloor,\, S - 1 - s\right)
		\le R^2 S \left(\frac{1}{2} + O\!\left(\frac{1}{C}\right)\right)\log X + O(X^3).
	\end{equation}
	For any integer $k \ge 0$, we have $\sum_{0 \le s < S} \min(k, S - 1 - s) \ge Sk - k^2$. Applying this with $k = \lfloor r/p \rfloor$ and noting that $\sum_{p \le X} (\log p) \sum_{0 \le r < R} (r/p)^2 = O(R^3) = O(X^3)$ and $\sum_{p \le X} (\log p) RS = O(X^3)$, the left-hand side of~\eqref{eq:compare} is at least
	\[
	2S \sum_{\substack{p \le X \\ \chi(p) = -1}} \log p \sum_{0 \le r < R} \frac{r}{p} - O(X^3) = R^2 S \sum_{\substack{p \le X \\ \chi(p) = -1}} \frac{\log p}{p} - O(X^3).
	\]
	Dividing both sides of~\eqref{eq:compare} by $R^2 S$ yields Theorem~\ref{thm:main}.
	
	\begin{table}[h]
		\centering
		\begin{tabular}{llll}
			\toprule
			Feature & Gram Matrix~\cite{green2026siegel} & Approach A (Weil Restriction) & Approach B (Lattice Index) \\
			\midrule
			Invariant & $\det(V V^*) \in \mathbb{Z}_{>0}$ & $|\det \operatorname{Res}_{K/\mathbb{Q}}(M)| = |\mathrm{N}_{K/\mathbb{Q}}(\det M)|$ & $I = [\Lambda_{\mathrm{sat}} : \Lambda] \in \mathbb{Z}_{>0}$ \\
			Choice of minor & None & Required ($M \in \mathrm{M}_{RS}(\mathcal{O}_K)$) & None \\
			Conjugation & Complex ($\overline{\alpha}$) & Galois ($\alpha'$) & Galois ($\alpha'$) \\
			Origin of factor $2$ & Matrix squaring & $[K:\mathbb{Q}] = 2$, $\mathrm{N}_{K/\mathbb{Q}}(p) = p^2$ & $\operatorname{rank}_{\mathbb{Z}}(\mathcal{O}_K) = 2$ \\
			\bottomrule
		\end{tabular}
		\caption{Comparison of the three matrix/lattice formulations.}
	\end{table}
	
	\vspace{1cm}
	
	\noindent
	\textbf{Acknowledgement.} This article is purely expository, and the author does not claim originality in the interpretation of the various mathematical objects. It is intended for his own lectures in one of the courses he often teaches at the Indian Statistical Institute, Bangalore Centre: Algebraic Number Theory, Analytic Number Theory or Number Theory. Gemini Neon was used extensively in the preparation of this article, in a vibemathing session spanning several hours. The extension of these arguments to arbitrary quadratic extensions of number fields $L/K$ is being worked out in a separate note.

\end{document}